\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{becker}{Theorem (Becker)}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\PP}{\mathbb{P}}

\begin{document}

\hypersetup{pdftitle={The product of 1-1/s(n) over Sylvester's sequence},pdfauthor={Shawn Krisman}}
\title[The product of $1-1/s_n$ over Sylvester's sequence]{The product of $1-1/s_n$ over Sylvester's sequence:
irrationality exponent $12/5$ and independence from Cahen's constant}

\author{Shawn Krisman}


\begin{abstract}
Let $x_0\ge2$ be an integer and $x_{n+1}=x_n^2-x_n+1$; for $x_0=2$ this is Sylvester's sequence
$2,3,7,43,1807,\dots$. We prove that the product $K(x_0)=\prod_{n\ge0}(1-1/x_n)$ is transcendental and that its
irrationality exponent is exactly $12/5$. The lower bound comes from explicit approximants with reduced
denominators $x_{n-1}x_n^2$, made possible by a collapse of the denominators of the partial products; the upper
bound comes from a second family built from the $[4/4]$ Pad\'e approximant of $F(w)=\prod_{m\ge0}(1-T^m(w))$,
$T(w)=w^2/(1-w+w^2)$. Using Becker's form of Mahler's method and a function-level argument, we also show that
$K(x_0)$ is algebraically independent of $\sum_{n\ge0}(-1)^n/(x_n-1)$, and also of $\sum_{n\ge0}1/(x_n-1)$. For
$x_0=2$: $K(2)=0.27891524\ldots$ is algebraically independent of Cahen's constant. Along the orbits of $x^2-ax+a$
the product $\prod_{n\ge0}(1-a/x_n)$ is transcendental for all algebraic $a\ne0$ and $x_0$ with $x_n\to\infty$, and
for $a=-1$ and an integer $x_0\ge2$ its irrationality exponent is exactly $36/17$.
\end{abstract}

\maketitle

\section{Introduction}

Sylvester's sequence $s_0=2$, $s_{n+1}=s_n^2-s_n+1$, that is $2,3,7,43,1807,\dots$, appears in the greedy Egyptian
fraction expansion $1=\sum_{n\ge0}1/s_n$ \cite{Syl1880}. Two series built on it are classical. Cahen \cite{Cahen1891}
showed that
\[
C=\sum_{n\ge0}\frac{(-1)^n}{s_n-1}=0.64341054628833802618\ldots
\]
is irrational. Davison and Shallit \cite{DS91} proved that $C$ is transcendental. Becker \cite{Bec92} obtained this
and much more from Mahler's method; Duverney, Kurosawa and Shiokawa \cite{DKS19} proved transcendence for a large
family of related series, among them $h_\infty=\sum_{n\ge0}1/(s_n-1)$, and Duverney and Shiokawa \cite{DSh20} showed
that $C$ has irrationality exponent $3$.

This note is about the multiplicative analogue
\[
K=\prod_{n\ge0}\Bigl(1-\frac1{s_n}\Bigr)=\frac12\cdot\frac23\cdot\frac67\cdot\frac{42}{43}\cdots
=0.27891524380843009466\ldots
\]
and its relatives. For an integer $x_0\ge2$ put $x_{n+1}=x_n^2-x_n+1$ and $K(x_0)=\prod_{n\ge0}(1-1/x_n)$, so that
$K=K(2)$. Recall that the irrationality exponent $\mu(\xi)$ of a real number $\xi$ is the supremum of the $\mu$ for
which $|\xi-p/q|<q^{-\mu}$ has infinitely many rational solutions $p/q$.

\begin{theoremA}
Let $x_0\ge2$ be an integer. Then $K(x_0)$ is transcendental and $\mu(K(x_0))=12/5$. More precisely, there are
rationals $p_n/q_n$ in lowest terms with $q_n=x_{n-1}x_n^2$ and
\[
K(x_0)\,q_n^{-12/5}<K(x_0)-\frac{p_n}{q_n}<2\,q_n^{-12/5}\qquad(n\ge2),
\]
and there are $c>0$ and $q_0$ such that $|K(x_0)-p/q|\ge c\,q^{-12/5}$ for all rationals $p/q$ with $q\ge q_0$.
\end{theoremA}

The approximants are $p_n/q_n=P_n\,(x_n^2-x_n-1)/x_n^2$, where $P_n=\prod_{m<n}(1-1/x_m)$ is the partial product
(Theorem~\ref{thm:S}). The point is that $P_n$ has denominator only $x_{n-1}\approx x_n^{1/2}$ rather than about
$x_n$, because $x_{m+1}-1=x_m(x_m-1)$ (Lemma~\ref{lem:collapse}). Transcendence then follows from Roth's theorem.
For the upper bound we fill the gap between consecutive approximants with a second family coming from the $[4/4]$
Pad\'e approximant of the function $F$ below (Section~\ref{sec:upper}).

Write $T(w)=w^2/(1-w+w^2)$, so that $T(1/x)=1/(x^2-x+1)$, and put $u(w)=w/(1-w)$. Define
\begin{gather*}
F(w)=\prod_{m\ge0}\bigl(1-T^m(w)\bigr),\\
G(w)=\sum_{m\ge0}(-1)^m u\bigl(T^m(w)\bigr),\qquad H(w)=\sum_{m\ge0}u\bigl(T^m(w)\bigr),
\end{gather*}
where $T^m$ is the $m$-th iterate. These satisfy the Mahler-type functional equations
\begin{equation}\label{eq:fe}
F(w)=(1-w)F(Tw),\quad G(w)=-G(Tw)+u(w),\quad H(w)=H(Tw)+u(w).
\end{equation}
Since $T^k(1/3)=1/s_{k+1}$ we have $F(1/3)=2K$, $G(1/3)=1-C$ and $H(1/3)=h_\infty-1$.

\begin{theoremB}
Let $x_0\ge2$ be an integer, and put $C(x_0)=\sum_{n\ge0}(-1)^n/(x_n-1)$ and $h(x_0)=\sum_{n\ge0}1/(x_n-1)$. Then
$K(x_0)$ and $C(x_0)$ are algebraically independent over $\QQ$, and so are $K(x_0)$ and $h(x_0)$. In particular,
$K$ is algebraically independent of Cahen's constant $C$ and of $h_\infty$.
\end{theoremB}

Theorem~B follows from Becker's theorem \cite{Bec92} applied to two functions, once one knows that $F,G$ and $F,H$
are algebraically independent over $\CC(w)$. Becker leaves this function-level statement as a hypothesis, and his
corollaries cover series but not products. We prove it in Section~\ref{sec:function}. The key input is that $T$ is
conjugate to $z\mapsto z^2+\frac14$ and fixes $1$ and sends $\infty$ to $1$, so that zeros and poles of a
rational solution of a twisted equation $c(w)=\varepsilon(1-w)^e c(Tw)$ propagate along infinite backward orbits
(Lemma~\ref{lem:orbit}).

\subsection*{Other quadratic orbits}
The collapse $x_{m+1}-1=x_m(x_m-1)$ has the analogue $x_{m+1}-a=x_m(x_m-a)$ along the orbits of $x^2-ax+a$. In
Section~\ref{sec:orbits} we show that $K_a(x_0)=\prod_{n\ge0}(1-a/x_n)$ is transcendental for all algebraic $a\ne0$
and $x_0$ with $x_n\to\infty$ (Theorem~\ref{thm:F2}). For $a=-1$, that is for $\prod_{n\ge0}(1+1/x_n)$ with
$x_{n+1}=x_n^2+x_n-1$ ($2,5,29,869,\dots$), we prove that the irrationality exponent is exactly $36/17$ for every
integer $x_0\ge2$ (Theorems~\ref{thm:F1} and~\ref{thm:F1upper}). Here the main approximants already come from a
$[4/4]$ Pad\'e approximant: its denominator contains the factor $1+v$ of the functional equation, which collapses once
more and lowers the denominator by half a power. The upper bound needs a chain of eight Pad\'e approximants and a lemma
on the common factors of their numerators and denominators. For $x^d-x^{d-1}+1$ with $d\ge3$ the exponent is $d$
(Remark~\ref{rem:F8}).

\subsection*{Literature}
The irrationality of $K(x_0)$ is covered by the general criteria of Badea and Duverney; its transcendence, its
exact irrationality exponent and the algebraic independence in Theorem~B are new as far as we know. Badea's
irrationality criterion for products $\prod(1+b_n/a_n)$ \cite{Bad86}, as recorded in the survey \cite[\S4]{KN16},
applies to $1/K=\prod(1+1/(s_n-1))$ and gives the irrationality of $K$ only; it works with the partial products,
whose denominators $s_{N-1}$ give errors of size about $q^{-2}$. Duverney \cite{Duv24} treats products
$\prod(1+r_n/u_n)$ with $u_{n+1}=\alpha u_n^2+O(u_n^\gamma)$, gives a necessary and sufficient criterion for
rationality, and proves $\mu\le8/\min(1,2-\gamma)+1$ in the irrational case (we rely on the zbMATH review,
Zbl~1552.11074). With $r_n=-1$, $\alpha=1$, $\gamma=1$ this covers $K(x_0)$: it is irrational with $\mu(K(x_0))\le9$. Nyblom's transcendence criterion for $\prod(1+1/a_n)$
\cite{Nyb04} needs $a_{n+1}$ to grow like a power $a_n^{\lambda}$ with $\lambda>2$ (see \cite[\S4]{KN16}), and the
criteria of Han\v{c}l and Kolouch \cite{HK11,HK13} and of Laursen \cite{Lau25} need faster than doubly exponential
growth ($\limsup a_n^{2^{-n}}=\infty$, or a stronger condition), whereas $s_n^{2^{-n}}\to1.597\ldots$; the
transcendence results of \cite{HKPS12} concern products of a different shape. McLaughlin \cite{McL07} proves transcendence of $\prod(1+1/f_n(M))$, with $f_n$ the
$n$-th iterate of $f\in\ZZ[x]$, only for $\deg f\ge3$; since $1/K(x_0)=\prod(1+1/z_n)$ with $z_{n+1}=z_n^2+z_n$,
our case is $f=x^2+x$, which is not among his degree-two families. Duverney, Kurosawa and Shiokawa \cite{DKS19}
treat series only; their exact exponents for generalized Hone series \cite{DKS20} are always at least $(3+\sqrt5)/2$,
so they do not cover the products of Section~\ref{sec:orbits} (Remark~\ref{rem:hone}). The general machinery of Becker \cite{Bec92} and T\"opfer \cite{Top95} gives transcendence of $K$
once $F$ is known to be transcendental over $\CC(w)$ (Remark~\ref{rem:algebraic}); we supply that step. The decimal
expansions of $K$ and $1/K=3.58531855\ldots$ do not appear in the OEIS.

The upper-bound argument is in the spirit of Bugeaud, Han, Wen and Yao \cite{BHWY16}, who combine Pad\'e
approximants of a generating function with its functional equation. The feature here is a non-normal Pad\'e table:
the entry $1-w-w^2$ of type $[2/0]$ has contact order $6$, which produces the exponent $12/5>2$, and a normal
entry just outside its block, of type $[4/4]$, caps the exponent at $12/5$ (Remark~\ref{rem:pade}).

\subsection*{Rigour and computations}
Theorems, propositions and lemmas are proved in full, given the cited theorems of Roth and Becker. The only
machine inputs are finite exact polynomial identities and the finitely many integers in Table~\ref{tab:chain}
(Lemmas~\ref{lem:pade} and~\ref{lem:R44}, proof of Theorem~\ref{thm:S}, Table~\ref{tab:chain}).
Numerical observations are labelled; scripts and outputs are in \texttt{anc/} (Section~\ref{sec:anc}).

\section{Preliminaries}\label{sec:prelim}

Throughout, $x_0\ge2$ is an integer, $p(x)=x^2-x+1$, $x_{n+1}=p(x_n)$, $P_n=\prod_{m<n}(1-1/x_m)$ and $K=K(x_0)$.
The sequence is increasing, $x_1\ge3$ and $x_2\ge7$, and $x_n\to\infty$ doubly exponentially.

\begin{lemma}\label{lem:telescope}
For every $m\ge0$ we have $x_{m+1}-1=x_m(x_m-1)$, hence $x_m-1=(x_0-1)\prod_{j<m}x_j$, and
\[
\frac1{x_m}=\frac1{x_m-1}-\frac1{x_{m+1}-1},\qquad \sum_{m\ge N}\frac1{x_m}=\frac1{x_N-1}.
\]
Moreover $x_m\equiv1$ modulo $x_0-1$ and modulo $x_j$ for every $j<m$.
\end{lemma}

\begin{proof}
The first identity is $p(x)-1=x(x-1)$, and the product formula follows by induction. Then
$1/(x_m-1)-1/(x_m(x_m-1))=1/x_m$, and the series telescopes because $x_m\to\infty$. The congruences follow from the
product formula.
\end{proof}

In particular $P_n\in(K,1-1/x_0]$ for $n\ge1$ and, by the Weierstrass inequality
$\prod(1-a_m)\ge1-\sum a_m$,
\begin{equation}\label{eq:Pn}
1\le \frac{P_n}{K}\le\Bigl(1-\frac1{x_n-1}\Bigr)^{-1}.
\end{equation}

\begin{lemma}[analyticity]\label{lem:analytic}
Let $\rho=\sqrt2-1$. For $0<r<\rho$ put $\lambda=r/(1-r-r^2)$. Then $\lambda<1$, and $|T(w)|\le\lambda|w|$ for
$|w|\le r$. Consequently $F$, $G$ and $H$ converge uniformly on $|w|\le r$ and are holomorphic on the disc
$|w|<\rho$. Their Taylor series have integer coefficients, $F(0)=1$, and for $|w|<\rho$ the iterates $T^m(w)$ stay
in the punctured disc $0<|z|<\rho$ when $w\ne0$.
\end{lemma}

\begin{proof}
For $|w|\le r$ we have $|1-w+w^2|\ge1-r-r^2>0$, so $|T(w)|=|w|^2/|1-w+w^2|\le\lambda|w|$, and $\lambda<1$ is
equivalent to $r^2+2r-1<0$, that is $r<\rho$. Hence $T$ maps $|w|\le r$ into itself and $|T^m(w)|\le\lambda^m|w|$.
Each $T^m$ is holomorphic on $|w|\le r$, and $\sum_m|T^m(w)|\le r/(1-\lambda)$ and
$\sum_m|u(T^m(w))|\le r/((1-r)(1-\lambda))$ there. So the product $F$ and the series $G,H$ converge uniformly and
define holomorphic functions on $|w|<\rho$. Since $T(w)\in w^2\ZZ[[w]]$, induction gives
$T^m(w)\in w^{2^m}\ZZ[[w]]$, so the product and the series also converge $w$-adically in $\ZZ[[w]]$; uniform
convergence identifies these formal limits with the Taylor series. Finally $T(w)=0$ only for $w=0$.
\end{proof}

Since $1/x_n\le1/3<\rho$ for $n\ge1$ and $T(1/x_m)=1/x_{m+1}$, we get
\begin{equation}\label{eq:KF}
K=P_n\,F(1/x_n)\qquad(n\ge1).
\end{equation}

\begin{lemma}[covering]\label{lem:cover}
Let $\xi\in\RR$, and let $p'/Q$ be a rational number with $Q\ge1$ (not necessarily in lowest terms) and
$e=|\xi-p'/Q|$. If $p/q\ne p'/Q$ and $q\le1/(2Qe)$, then $|\xi-p/q|\ge1/(2qQ)$.
\end{lemma}

\begin{proof}
$|\xi-p/q|\ge|p/q-p'/Q|-e\ge1/(qQ)-1/(2qQ)$.
\end{proof}

\section{The approximants and the lower bound}\label{sec:lower}

\begin{lemma}[denominator collapse]\label{lem:collapse}
For $n\ge1$ the number $M_n=x_{n-1}P_n$ is an integer, and $M_n$ is a product of $x_0-1$ and of numbers $x_j-1$
with $j\le n-2$.
\end{lemma}

\begin{proof}
$M_1=x_0-1$, and $M_{n+1}=x_nP_{n+1}=P_n(x_n-1)=P_n\,x_{n-1}(x_{n-1}-1)=M_n(x_{n-1}-1)$ by
Lemma~\ref{lem:telescope}.
\end{proof}

So $P_n=M_n/x_{n-1}$, with $x_{n-1}<\sqrt{x_n}+\frac12$ because $x_n=(x_{n-1}-\frac12)^2+\frac34$. Without the
collapse the denominator of $P_n$ would be of size $x_n$; this is what happens in the controls of
Section~\ref{sec:controls}.

\begin{theorem}\label{thm:S}
For $n\ge1$ put
\[
\frac{p_n}{q_n}=P_n\,\frac{x_n^2-x_n-1}{x_n^2}=\frac{M_n(x_n^2-x_n-1)}{x_{n-1}x_n^2}.
\]
Then this fraction is in lowest terms, so $q_n=x_{n-1}x_n^2$, and
\begin{equation}\label{eq:S}
\frac{K}{x_n^2x_{n+1}^2}<K-\frac{p_n}{q_n}\le P_n\Bigl(1+\frac1{2x_{n+1}}\Bigr)\frac1{x_n^2x_{n+1}^2}
<\frac1{x_n^2x_{n+1}^2}.
\end{equation}
For $n\ge2$ this gives $K\,q_n^{-12/5}<K-p_n/q_n<2\,q_n^{-12/5}$.
\end{theorem}

\begin{proof}
\emph{Lowest terms.} Let $\ell$ be a prime dividing $x_{n-1}x_n^2$. By Lemma~\ref{lem:telescope},
$x_n\equiv1\pmod{x_{n-1}}$, so $x_n^2-x_n-1\equiv-1$ modulo $x_n$ and modulo $x_{n-1}$, and $\ell\nmid x_n^2-x_n-1$.
If $\ell\mid M_n$, then by Lemmas~\ref{lem:collapse} and~\ref{lem:telescope} $\ell$ divides $x_0-1$ or some $x_i$
with $i\le n-3$; then $x_{n-1}\equiv x_n\equiv1\pmod\ell$, a contradiction.

\emph{Error.} Write $x=x_n$ and $y=x_{n+1}=x^2-x+1$, let $R=\prod_{m\ge n+2}(1-1/x_m)$ and
$\tau=\sum_{m\ge n+2}1/x_m$. By Lemma~\ref{lem:telescope}, $\tau=1/(x_{n+2}-1)=1/(xy(x-1))$. The Bonferroni
inequalities $1-\sum a_m\le\prod(1-a_m)\le1-\sum a_m+\sum_{i<j}a_ia_j$ for $a_m\in[0,1]$ give $1-R=\tau-\delta$
with $0\le\delta\le\tau^2/2$. Since $(1-1/x)(1-1/y)=(x-1)^2/y$,
\[
\prod_{m\ge n}\Bigl(1-\frac1{x_m}\Bigr)=\frac{(x-1)^2}{y}\,(1-\tau+\delta).
\]
The identities
\[
\frac{(x-1)^2}{y}-\frac{x^2-x-1}{x^2}=\frac1{x^2y},\qquad
\frac1{x^2y}-\frac{(x-1)^2\tau}{y}=\frac1{x^2y}-\frac{x-1}{xy^2}=\frac1{x^2y^2}
\]
follow from $(x^2-x)^2-(x^2-x-1)(x^2-x+1)=1$ and $y-x(x-1)=1$ (\texttt{anc/verify.py} checks them
symbolically). Multiplying by $P_n$ and using \eqref{eq:KF},
\[
K-\frac{p_n}{q_n}=P_n\Bigl(\frac1{x^2y^2}+\frac{(x-1)^2\delta}{y}\Bigr),\qquad
0\le\frac{(x-1)^2\delta}{y}\le\frac{(x-1)^2\tau^2}{2y}=\frac1{2x^2y^3}.
\]
This is \eqref{eq:S}: the lower bound uses $P_n>K$, and the last inequality uses $P_n\le1-1/x_0$ and
$x_{n+1}>x_0$, which give $P_n(1+1/(2x_{n+1}))\le(1-1/x_0)(1+1/(2x_0))<1$.

\emph{Exponent.} Let $n\ge2$, so $x\ge7$. Since $y\le x^2$ and $x\le x_{n-1}^2$, we get
$x^2y^2\le x^6\le(x_{n-1}x^2)^{12/5}=q_n^{12/5}$, which gives the lower bound. For the upper bound,
$x_{n-1}<\sqrt x+\frac12$ and $y\ge x^2(1-1/x+1/x^2)$ give
\[
q_n^{12/5}\,\frac1{x^2y^2}\le\frac{(1+1/(2\sqrt x))^{12/5}}{(1-1/x+1/x^2)^2},
\]
which decreases in $x$ and is $1.9673\ldots<2$ at $x=7$ (\texttt{anc/cheb\_control.py}).
\end{proof}

\begin{corollary}\label{cor:lower}
$K(x_0)$ is transcendental and $\mu(K(x_0))\ge12/5$.
\end{corollary}

\begin{proof}
The errors $K-p_n/q_n$ are positive and tend to $0$, so the $p_n/q_n$ are infinitely many distinct rationals with
$|K-p_n/q_n|<2q_n^{-12/5}$. If $K=a/b$ were rational, then $K\ne p_n/q_n$ would give $1/(bq_n)\le2q_n^{-12/5}$,
which is false for large $n$. So $K$ is irrational, $\mu(K)\ge12/5$, and by Roth's theorem \cite{Roth55} $K$ is not
algebraic.
\end{proof}

\begin{remark}[numerical]\label{rem:cf}
For $x_0\in\{2,4,5\}$ and $2\le n\le9$, $p_n/q_n$ is exactly the convergent of the continued fraction of $K$ that
precedes a very large partial quotient $a\approx x_n/K$ (\texttt{anc/verify.py}, \texttt{anc/fac.py}). In the exact
continued fraction of $K(2)$ up to $q\approx2^{1732}$, and of $K(3)$, $K(10)$ over similar ranges, all other partial
quotients are below $2^{11}$ (\texttt{anc/levels.py}). We do not use this.
\end{remark}

\section{The upper bound}\label{sec:upper}

Put
\[
A(w)=1-3w+4w^2-2w^3-w^4,\qquad B(w)=1-2w+3w^2-w^3+w^4.
\]

\begin{lemma}\label{lem:pade}
$F(w)B(w)-A(w)=w^9+O(w^{10})$ in $\ZZ[[w]]$. Consequently there are $r_1\in(0,\rho)$ and $M>0$ such that
$F(w)-A(w)/B(w)=w^9h(w)$ with $h$ holomorphic on $|w|<r_1$ and $|h(w)-1|\le M|w|$ for $|w|\le r_1/2$.
\end{lemma}

\begin{proof}
Since $T^m(w)\in w^{2^m}\ZZ[[w]]$, the coefficients of $F$ up to $w^{15}$ are those of the finite product
$\prod_{m\le3}(1-T^m(w))$. Exact computation (\texttt{anc/pade44.py}, \texttt{anc/ser.py}) gives
\[
F(w)=1-w-w^2+w^6+2w^7+w^8-2w^9-4w^{10}-2w^{11}+4w^{12}+\cdots
\]
and $FB-A=w^9+O(w^{10})$; in fact $F-A/B=w^9+4w^{10}+O(w^{11})$. Since $B(0)=1$, $A/B$ is holomorphic near $0$,
and $F$ is holomorphic on $|w|<\rho$ by Lemma~\ref{lem:analytic}. So $h=(F-A/B)w^{-9}$ is holomorphic near $0$ with
$h(0)=1$.
\end{proof}

Let $\tilde A(x)=x^4A(1/x)=x^4-3x^3+4x^2-2x-1$ and $\tilde B(x)=x^4B(1/x)=x^4-2x^3+3x^2-x+1=x^2(x-1)^2+2x^2-x+1>0$.
Define the \emph{filler} approximants
\[
\alpha_n=P_n\frac{\tilde A(x_n)}{\tilde B(x_n)}=\frac{M_n\tilde A(x_n)}{x_{n-1}\tilde B(x_n)}\qquad(n\ge1).
\]

\begin{lemma}\label{lem:filler}
As $n\to\infty$, with $x=x_n$:
\begin{enumerate}
\item $\alpha_n$ has the denominator $Q_n=x_{n-1}\tilde B(x)\le(1+o(1))\,x^{9/2}$;
\item $K-\alpha_n=K\,x^{-9}(1+O(x^{-1}))$.
\end{enumerate}
The implied constants depend only on $x_0$.
\end{lemma}

\begin{proof}
(1) follows from $M_n,\tilde A(x),\tilde B(x)\in\ZZ$ and $x_{n-1}<\sqrt x+\frac12$. For (2), by \eqref{eq:KF} and
Lemma~\ref{lem:pade}, $K-\alpha_n=P_n\,(F-A/B)(1/x)=P_n\,x^{-9}h(1/x)$ once $1/x\le r_1/2$, and
$P_n/K=1+O(1/x)$ by \eqref{eq:Pn}.
\end{proof}

All $o(1)$ and $O(\cdot)$ terms here and below are explicit functions of $x_n$ alone, by \eqref{eq:Pn} and
Lemma~\ref{lem:pade}; this is where the analyticity Lemma~\ref{lem:analytic} is used.

\begin{theorem}\label{thm:upper}
There are $c>0$ and $q_0$ such that $|K-p/q|\ge c\,q^{-12/5}$ for every rational $p/q$ with $q\ge q_0$. Hence
$\mu(K(x_0))\le12/5$.
\end{theorem}

\begin{proof}
Let $n$ be large and write $x=x_n$, $y=x_{n+1}$. We use three approximants.
\begin{itemize}
\item $S_n=p_n/q_n$ with $Q=q_n$ and error $e<x^{-2}y^{-2}$ by \eqref{eq:S}. Since $y\ge x^2(1-1/x)$ and
$x_{n-1}<\sqrt x+\frac12$, we get $1/(2Qe)>y^2/(2x_{n-1})\ge x^{7/2}/3$ for large $n$.
\item $\alpha_n$ with $Q=Q_n\le2x^{9/2}$ and $e=Kx^{-9}(1+o(1))$ by Lemma~\ref{lem:filler}, so
$1/(2Qe)\ge x^{9/2}(1-o(1))/(2K)\ge x^{9/2}/(3K)$.
\item $S_{n+1}$ with $Q=q_{n+1}=x\,y^2\le x^5$; by the first item at $n+1$, $1/(2Qe)>y^{7/2}/3$.
\end{itemize}
Consider the ranges
\[
I_n=\Bigl(\frac{x^{7/2}}3,\ \frac{x^{9/2}}{3K}\Bigr],\qquad J_n=\Bigl(\frac{x^{9/2}}{3K},\ \frac{y^{7/2}}3\Bigr].
\]
Since $I_{n+1}$ starts where $J_n$ ends, the ranges $I_n\cup J_n$ for $n\ge n_0$ cover all $q>x_{n_0}^{7/2}/3$.
Let $p/q$ be in lowest terms.

\emph{Case $q\in I_n$, $p/q\ne\alpha_n$.} Lemma~\ref{lem:cover} with $\alpha_n$ gives $|K-p/q|\ge1/(2qQ_n)$.
Since $x^{7/2}<3q$, we have $Q_n\le2x^{9/2}<2(3q)^{9/7}$, and so $|K-p/q|\gg q^{-1-9/7}=q^{-16/7}$.

\emph{Case $q\in J_n$, $p/q\ne S_{n+1}$.} Lemma~\ref{lem:cover} with $S_{n+1}$ gives $|K-p/q|\ge1/(2qx^5)$. Since
$x^{9/2}<3Kq$, we have $x^5<(3Kq)^{10/9}$, and so $|K-p/q|\gg q^{-19/9}$.

\emph{Case $p/q=S_{n+1}$.} By Theorem~\ref{thm:S}, $q=q_{n+1}$ and $|K-p/q|>K\,q^{-12/5}$.

\emph{Case $p/q=\alpha_n$.} By Lemma~\ref{lem:filler} and \eqref{eq:S}, $K-\alpha_n\ge\frac K2x^{-9}$ while
$K-S_{n+1}<2q_{n+1}^{-12/5}=O(x^{-12})$; so $\alpha_n\ne S_{n+1}$ for large $n$, and
\[
\frac1{q\,x^5}\le\frac1{q\,q_{n+1}}\le|\alpha_n-S_{n+1}|\le|K-\alpha_n|+|K-S_{n+1}|\le2Kx^{-9}.
\]
Hence $q\ge x^4/(2K)$, that is $x\le(2Kq)^{1/4}$, and
\[
|K-\alpha_n|\ge\frac K2\,x^{-9}\ge\frac K2\,(2Kq)^{-9/4}\gg q^{-9/4}.
\]
So $|K-\alpha_n|\asymp x^{-9}\gg q^{-9/4}$, and $9/4<12/5$.

In all cases $|K-p/q|\gg q^{-\max(16/7,\,19/9,\,12/5,\,9/4)}=q^{-12/5}$, with constants depending only on $x_0$.
\end{proof}

Theorem~A is Corollary~\ref{cor:lower} together with Theorems~\ref{thm:S} and~\ref{thm:upper}.

\begin{remark}[the Pad\'e table of $F$]\label{rem:pade}
Since $F-(1-w-w^2)=w^6+O(w^7)$, the approximant $1-w-w^2$ fills the square block of the Pad\'e table with
$2\le m\le5$, $0\le k\le3$; accordingly the $[3/3]$ and $[4/3]$ systems are singular (\texttt{anc/pade44.py}). In
terms of $w=1/x_n$, the approximant $S_n$ is $P_n\cdot[2/0](w)$, and $S_{n+1}$ is $P_n\cdot[5/4](w)$, where $[5/4]$
has denominator $(1-w+w^2)^2$ and contact order $12$. The approximant $S_n$ (denominator $\approx x^{5/2}$) covers
$q$ up to about $x^{7/2}$, and $S_{n+1}$ alone would cover $q>x^{7/2}$ only with the exponent
$1+5/(7/2)=17/7>12/5$. The $[4/4]$ entry, with denominator $x^{9/2}$ and error $x^{-9}$, closes this gap.
\end{remark}

\section{Function-level independence}\label{sec:function}

Let $\sigma$ be the endomorphism $f\mapsto f\circ T$ of the field $\CC((w))$ of formal Laurent series. It is
injective, maps $\CC(w)$ into itself, and the $w$-adic valuation satisfies $v(\sigma f)=2v(f)$, since
$T(w)=w^2+O(w^3)$. As maps of $\PP^1$, $T(0)=0$, $T^{-1}(0)=\{0\}$, $T(1)=T(\infty)=1$, and
\[
1-T(w)=\frac{1-w}{1-w+w^2}.
\]
In the coordinate $z=1/w$, $T$ becomes $z\mapsto z^2-z+1$, and $t=z-\frac12$ conjugates this to $t\mapsto t^2+\frac14$.
A point of $\PP^1$ is exceptional for a rational map if its backward orbit is finite. For the polynomial
$t^2+\frac14$ the only exceptional point is $\infty$, because a finite exceptional point would be a totally ramified
fixed point, hence equal to the critical point $0$, and $0\mapsto\frac14\ne0$. Hence:

\emph{The only exceptional point of $T$ is $w=0$; every $a\in\PP^1\setminus\{0\}$ has an infinite backward orbit.}

\begin{lemma}[orbit lemma]\label{lem:orbit}
Let $c\in\CC(w)$, $e\in\ZZ$ and $\varepsilon\in\CC^\times$ satisfy $c(w)=\varepsilon(1-w)^e c(Tw)$. Then $c=0$, or
$e=0$, $\varepsilon=1$ and $c$ is constant.
\end{lemma}

\begin{proof}
Let $c\ne0$, and let $a\in\PP^1\setminus\{0,1,\infty\}$ be a zero or pole of $c$. Every $b\in T^{-1}(a)$ lies
outside $\{0,1,\infty\}$, because $0,1,\infty$ map to $0$ or $1$. At such a $b$ the factor $(1-w)^e$ is a unit and
$c\circ T$ has a zero or pole, so $c$ has a zero or pole at $b$. Thus the whole backward orbit of $a$ consists of
zeros and poles of $c$, which is impossible since it is infinite. Hence $c=\kappa w^\alpha(1-w)^\beta$ with
$\kappa\ne0$, and
\[
c(Tw)=\kappa\,w^{2\alpha}(1-w)^{\beta}(1-w+w^2)^{-\alpha-\beta}.
\]
Comparing orders at $0$ gives $\alpha=2\alpha$, so $\alpha=0$; at the roots of $1-w+w^2$ it gives $\alpha+\beta=0$, so
$\beta=0$; at $1$ it gives $e=0$; and then $\varepsilon=1$.
\end{proof}

\begin{lemma}\label{lem:Ftrans}
$F$ is transcendental over $\CC(w)$.
\end{lemma}

\begin{proof}
Suppose not, and let $\Phi(Y)=Y^m+c_{m-1}Y^{m-1}+\dots+c_0$ be the minimal polynomial of $F$ over $\CC(w)$, with
$m\ge1$ and $c_0\ne0$ (as $\Phi$ is irreducible and $F\ne0$). Applying $\sigma$ to $\Phi(F)=0$ and using
$\sigma F=F/(1-w)$ shows that $(1-w)^m\Phi^\sigma(Y/(1-w))$, where $\Phi^\sigma$ has coefficients $\sigma c_i$, is a
monic polynomial of degree $m$ over $\CC(w)$ vanishing at $F$. By uniqueness it equals $\Phi$, and comparing constant
terms gives $c_0(w)=(1-w)^mc_0(Tw)$. Lemma~\ref{lem:orbit} forces $m=0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:indep}
$F$ and $G$ are algebraically independent over $\CC(w)$, and so are $F$ and $H$.
\end{proposition}

\begin{proof}
We treat $G$ and $H$ together, writing $\eta=+1$ for $G$ and $\eta=-1$ for $H$, so that the function $\Psi\in\{G,H\}$
satisfies $\Psi+\eta\,\sigma\Psi=u$ by \eqref{eq:fe}. Let $L=\CC(w)(F)\subset\CC((w))$. By Lemma~\ref{lem:Ftrans},
$L$ is a rational function field in $Y=F$ over $\CC(w)$, and $\sigma(L)\subset L$ with $\sigma$ acting by
$R(Y)\mapsto R^\sigma(Y/(1-w))$. We denote this action by $\hat\sigma$; on $\CC(w)[Y]$ it is an injective ring
homomorphism. Suppose that $\Psi$ is algebraic over $L$.

\emph{Step 1: $\Psi$ differs from an element of $L$ by a constant.} Let $Q(Z)=Z^k+c_{k-1}Z^{k-1}+\dots$ be the
minimal polynomial of $\Psi$ over $L$. Applying $\sigma$ to $Q(\Psi)=0$ and using $\sigma\Psi=\eta(u-\Psi)$, the
polynomial $(\eta)^{k}(-1)^kQ^{\hat\sigma}(\eta(u-Z))$ is monic of degree $k$ over $L$ and vanishes at $\Psi$, so it
equals $Q$. Comparing the coefficients of $Z^{k-1}$ gives $c_{k-1}+\eta\,\sigma c_{k-1}=-ku$, so
$g=-c_{k-1}/k\in L$ satisfies $g+\eta\,\sigma g=u$. Then $D=\Psi-g\in\CC((w))$ satisfies $D=-\eta\,\sigma D$. If
$D\ne0$ then $v(D)=v(\sigma D)=2v(D)$, so $v(D)=0$. For $\eta=+1$ the constant term of $D+\sigma D$ is twice that of
$D$, a contradiction; so $D=0$. For $\eta=-1$, if $D$ is not constant then $D-D(0)$ has valuation $s\ge1$ and is fixed
by $\sigma$, so $s=2s$, a contradiction; so $D$ is constant. In both cases there is $g\in L$ with
\begin{equation}\label{eq:g}
g+\eta\,\hat\sigma g=u.
\end{equation}

\emph{Step 2: the denominator of $g$ is a power of $Y$.} Write $g=A/B$ with $A,B\in\CC(w)[Y]$ coprime and $B$ monic
of degree $d$. Applying $\hat\sigma$ to a B\'ezout relation $UA+VB=1$ shows that $A^{\hat\sigma}$ and
$B^{\hat\sigma}$ are coprime. Clearing denominators in \eqref{eq:g} gives
\[
AB^{\hat\sigma}+\eta A^{\hat\sigma}B=u\,BB^{\hat\sigma}.
\]
Hence $B\mid AB^{\hat\sigma}$, so $B\mid B^{\hat\sigma}$; and $B^{\hat\sigma}\mid A^{\hat\sigma}B$, so
$B^{\hat\sigma}\mid B$. Both have degree $d$, and $B^{\hat\sigma}$ has leading coefficient $(1-w)^{-d}$, so
$B^{\hat\sigma}=(1-w)^{-d}B$. Writing $B=\sum_{i\le d}b_iY^i$, this says $b_i(w)=(1-w)^{d-i}b_i(Tw)$, and
Lemma~\ref{lem:orbit} gives $b_i=0$ for $i<d$. So $B=Y^d$.

\emph{Step 3: $g\in\CC(w)$.} Now $g=\sum_{i=-d}^{a}g_iY^i$ with $g_i\in\CC(w)$, and $\hat\sigma g=\sum
\sigma g_i\,(1-w)^{-i}Y^i$. Since $Y$ is transcendental over $\CC(w)$, \eqref{eq:g} can be compared coefficientwise.
For $i\ne0$ it gives $g_i(w)=-\eta(1-w)^{-i}g_i(Tw)$, and Lemma~\ref{lem:orbit} with $e=-i\ne0$ gives $g_i=0$. For
$i=0$ it gives $g_0+\eta\,\sigma g_0=u$ with $g_0\in\CC(w)$.

\emph{Step 4: $g_0(w)+\eta\,g_0(Tw)=u(w)$ has no solution in $\CC(w)$.} The right side has a pole at $1$. Since
$T(1)=1$, if $g_0$ were regular at $1$ the left side would be regular there; so $g_0$ has a pole at $1$. The map $T$
sends $\infty$ to $1$ and is locally biholomorphic there (in $s=1/w$, $T-1=(s-s^2)/(1-s+s^2)$ has a simple zero at
$s=0$), so $g_0\circ T$ has a pole at $\infty$; as $u(\infty)=-1$ is finite, $g_0=u-\eta\,g_0\circ T$ has a pole at
$\infty$. Now let $a\ne1$ be a pole of $g_0$ and $b\in T^{-1}(a)$. Then $b\notin\{1,\infty\}$, so $u$ is regular at
$b$ while $g_0\circ T$ has a pole at $b$; hence $g_0$ has a pole at $b$. Starting from $a=\infty$, whose preimages are
$e^{\pm i\pi/3}$, the backward orbit of $e^{i\pi/3}\ne0$ consists of poles of $g_0$ and is infinite, a contradiction.

So $\Psi$ is transcendental over $L$, and with Lemma~\ref{lem:Ftrans} the pair $F,\Psi$ is algebraically
independent over $\CC(w)$.
\end{proof}

\begin{remark}[planted control]\label{rem:planted}
Replace $u$ by $u_0(w)=w$. Then $H_0=\sum_mT^m(w)$ satisfies $H_0-\sigma H_0=w$, and $H_0(1/2)=\sum_n1/s_n=1$ is
rational. Here Step 4 fails, exactly at its first assertion: $g_0=w/(1-w)$ is a rational solution of
$g_0-\sigma g_0=w$, since $T/(1-T)=w^2/(1-w)$, and $u_0$ has no pole at $1$. This matches \cite[Example~1.5]{DKS19}.
\end{remark}

\section{Values: proof of Theorem B}\label{sec:values}

We use Becker's theorem as printed in \cite[Definition~1, p.~184, and Theorem, p.~185]{Bec92}.

\begin{becker}
Let $p(z)=\sum_{i=0}^dp_iz^i\in\CC[z]$ have algebraic coefficients and degree $d\ge2$, let $Tz=p(z^{-1})^{-1}$, let
$\rho>0$ be the positive root of $\rho^{d-1}+\sum_{i<d}|p_i|\rho^{d-i}=|p_d|$, and put $U_T=\{0<|z|<\rho\}$. Let
$f_1,\dots,f_m$ be power series with algebraic coefficients which converge in a neighbourhood $U$ of $0$, are
algebraically independent over $\CC(z)$, and satisfy $f_i(z)=a_i(z)f_i(Tz)+b_i(z)$, where $a_i,b_i$ are rational
functions with algebraic coefficients. Let $\alpha\in U_T\cap U$ be algebraic and such that no $T^k\alpha$ $(k\ge0)$
is a pole of any $b_i$ or a zero of any $a_i$. Then $f_1(\alpha),\dots,f_m(\alpha)$ are algebraically independent
over $\QQ$.
\end{becker}

There is no sign or size condition on the coefficients of $p$; this is used in Section~\ref{sec:orbits}.

\begin{proof}[Proof of Theorem B]
Take $p(z)=z^2-z+1$, so that $1/p(1/z)=z^2/(1-z+z^2)=T(z)$. The defining equation of $\rho$ reads
$\rho+\rho^2+\rho=1$, so $\rho=\sqrt2-1$, which is the $\rho$ of Lemma~\ref{lem:analytic}. Take $m=2$ and
$(f_1,f_2)=(F,G)$ or $(F,H)$; these are power series with integer coefficients, algebraically independent over
$\CC(w)$ by Proposition~\ref{prop:indep}, and they satisfy \eqref{eq:fe} with $a_1=1-w$, $b_1=0$, $a_2=\mp1$,
$b_2=u$. By Lemma~\ref{lem:analytic} they converge on $|w|<\rho$, so we may take $U=\{|w|<\rho\}$. Let
$\alpha=1/x_1$. Then $\alpha\le1/3<\rho$, so $\alpha\in U_T\cap U$. The orbit is $T^k\alpha=1/x_{k+1}$, which is
never $1$, the only pole of $u$ and the only zero of $1-w$, and the $a_i$ have no poles. By Becker's theorem,
$F(1/x_1)$ and $G(1/x_1)$ are algebraically independent, and so are $F(1/x_1)$ and $H(1/x_1)$. Finally
\begin{gather*}
F(1/x_1)=\frac{K(x_0)}{1-1/x_0},\\
G(1/x_1)=\frac1{x_0-1}-C(x_0),\qquad H(1/x_1)=h(x_0)-\frac1{x_0-1},
\end{gather*}
because $u(1/x)=1/(x-1)$; these are invertible affine changes with rational coefficients. (We start at $x_1$
because $1/x_0=1/2>\rho$ when $x_0=2$.)
\end{proof}

\begin{remark}[algebraic starting points]\label{rem:algebraic}
Becker's theorem with $m=1$ and Lemma~\ref{lem:Ftrans} give more, without an exponent: if $x_0$ is an algebraic
number whose orbit under $x\mapsto x^2-x+1$ tends to $\infty$, then $K(x_0)=\prod(1-1/x_n)$ is transcendental.
Indeed, for $n$ large, $1/x_n\in U_T$, the orbit $T^k(1/x_n)=1/x_{n+k}$ avoids $1$ (as $x_m=1$ would force a fixed
point), $P_n$ is a nonzero algebraic number, and $K(x_0)=P_nF(1/x_n)$. In the same way Proposition~\ref{prop:indep}
gives the algebraic independence of $K(x_0)$ and $C(x_0)$, and of $K(x_0)$ and $h(x_0)$, for such $x_0$.
\end{remark}

\begin{remark}
The three numbers $K$, $C$, $h_\infty$ together are not covered: that would need a description of the
$\hat\sigma$-invariant polynomials in $\CC(w)[Y,Z]$ for the pair $G,H$. We note that $\mu(K)=12/5$ while
$\mu(C)=3$ \cite{DSh20}.
\end{remark}

\section{Controls}\label{sec:controls}

Each argument above should fail on a nearby case where its conclusion is false or unknown. We record where.

\subsection*{\texorpdfstring{The orbit of $x^2-2$}{The orbit of x*x-2}}
Let $x_0\ge3$ be an integer and $x_{n+1}=x_n^2-2$. Then the analogous product is algebraic:
\begin{equation}\label{eq:cheb}
\prod_{n\ge0}\Bigl(1-\frac1{x_n}\Bigr)=\frac{\sqrt{x_0^2-4}}{x_0+1};
\end{equation}
for $x_0=3,4$ this is $\sqrt5/4$ and $2\sqrt3/5$. To prove \eqref{eq:cheb}, write $x_0=t+t^{-1}$ with $0<t<1$, so
$x_n=t^{-a}(1+t^{2a})$ with $a=2^n$. Since $t^{2a}-t^a+1=(1+t^{3a})/(1+t^a)$,
\[
1-\frac1{x_n}=\frac{1+t^{3a}}{(1+t^a)(1+t^{2a})},
\]
and $\prod_{n\ge0}(1+t^{c2^n})=1/(1-t^c)$ gives the product $(1-t)(1-t^2)/(1-t^3)=(t^{-1}-t)/(t^{-1}+1+t)$, which is
\eqref{eq:cheb} (checked in \texttt{anc/cheb\_control.py}). The method of Section~\ref{sec:lower} fails at Lemma~\ref{lem:collapse}: $x_{m+1}-1=x_m^2-3$
is not divisible by $x_m$, so $P_n$ keeps a denominator of size about $x_n$ and the analogue of $p_n/q_n$ only gives
exponent $2$. The method of Section~\ref{sec:function} fails at Lemma~\ref{lem:orbit}: for
$T_c(w)=w^2/(1-2w^2)$ one has $T_c(1)=-1$ and $T_c(\infty)=-\frac12$, so a chain of zeros and poles can end at $1$
or $\infty$, where $(1-w)^e$ contributes; indeed, by the computation above with $w=t/(1+t^2)$, the analogue
of $F$ is an algebraic function.

\subsection*{\texorpdfstring{The product $\prod(1+1/s_n)$}{The product of 1+1/s(n)}}
Here $s_m+1\equiv2\pmod{s_j}$ for $j<m$, so there is no denominator collapse, and Lemma~\ref{lem:collapse} has no
analogue. [Numerical] The continued fraction looks generic: up to $q\approx2^{508}$ the largest partial quotient is
about $2^{21}$ (\texttt{anc/controls.py}). We make no claim about this number.

\subsection*{\texorpdfstring{The series $\sum1/s_n=1$}{The series sum 1/s(n) = 1}}
See Remark~\ref{rem:planted}: Step 4 of Proposition~\ref{prop:indep} fails at its first assertion, as it must.

\section{Other quadratic orbits}\label{sec:orbits}

The denominator collapse of Lemma~\ref{lem:collapse} rests on $p(x)-1=x(x-1)$. It persists in a one-parameter family.
In this section $a\ne0$ is a complex number,
\[
p_a(x)=x^2-ax+a,\qquad x_{n+1}=p_a(x_n),\qquad K_a(x_0)=\prod_{n\ge0}\Bigl(1-\frac a{x_n}\Bigr),
\]
and $P_n=\prod_{m<n}(1-a/x_m)$. For $a=1$ this is the setting of Theorem~A. Put
\[
T_a(w)=\frac{w^2}{1-aw+aw^2},\qquad F_a(w)=\prod_{m\ge0}\bigl(1-a\,T_a^m(w)\bigr),
\]
so that $T_a(1/x)=1/p_a(x)$ and $F_a(w)=(1-aw)F_a(T_aw)$.

\begin{lemma}\label{lem:orbcollapse}
\begin{enumerate}
\item $x_{m+1}-a=x_m(x_m-a)$, hence $x_m-a=(x_0-a)\prod_{j<m}x_j$, and $P_n=M_n/x_{n-1}$ for $n\ge1$, where
$M_1=x_0-a$ and $M_{n+1}=M_n(x_{n-1}-a)$. If $a,x_0\in\ZZ$ then $M_n\in\ZZ$, and $x_m\equiv a$ modulo $x_0-a$ and
modulo $x_j$ for every $j<m$.
\item Let $\rho_a$ be the positive root of $|a|\rho^2+(1+|a|)\rho=1$. For $0<r<\rho_a$ we have $|T_a(w)|\le\lambda|w|$
on $|w|\le r$, with $\lambda=r/(1-|a|r-|a|r^2)<1$. Hence $F_a\in\ZZ[a][[w]]$ is holomorphic on $|w|<\rho_a$, and
$K_a(x_0)=P_nF_a(1/x_n)$ whenever $|x_n|>1/\rho_a$.
\item If $x_n\to\infty$, then $x_n\notin\{0,a\}$ for all $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $p_a(x)-a=x(x-a)$; the rest is the proof of Lemmas~\ref{lem:telescope} and~\ref{lem:collapse}:
$M_{n+1}=x_nP_{n+1}=P_n(x_n-a)=P_nx_{n-1}(x_{n-1}-a)$. (2) As in Lemma~\ref{lem:analytic}:
$|1-aw+aw^2|\ge1-|a|r-|a|r^2>0$, and $\lambda<1$ is equivalent to $|a|r^2+(1+|a|)r<1$. So $T_a$ maps $|w|\le r$
into itself, $T_a(w)\in w^2\ZZ[a][[w]]$, and the product converges uniformly and $w$-adically. If $|x_n|>1/\rho_a$, then
$1/x_m=T_a^{m-n}(1/x_n)$ for $m\ge n$, which gives the last identity. (3) $p_a(0)=p_a(a)=a$ and $a$ is fixed, so
$x_m\in\{0,a\}$ would force $x_k=a$ for all $k>m$.
\end{proof}

\subsection{Transcendence for every \texorpdfstring{$a\ne0$}{a not 0}}

\begin{lemma}[orbit lemma for $p_a$]\label{lem:orbita}
Let $a\ne0$, and let $c\in\CC(w)$, $e\in\ZZ$ and $\varepsilon\in\CC^\times$ satisfy
$c(w)=\varepsilon(1-aw)^ec(T_aw)$. Then $c=0$, or $e=0$, $\varepsilon=1$ and $c$ is constant.
\end{lemma}

\begin{proof}
Work in $z=1/w$ and write $\tilde c(z)=c(1/z)$. The equation becomes
$\tilde c(z)=\varepsilon\bigl((z-a)/z\bigr)^e\tilde c(p_a(z))$. Let $S=\{0,a,\infty\}$. Since $p_a(0)=p_a(a)=a$ and
$p_a(\infty)=\infty$, we have $p_a(S)\subset S$, so every preimage of a point outside $S$ lies outside $S$, and there
the factor $((z-a)/z)^e$ is a unit.

Suppose $\tilde c\ne0$ has a zero or pole at $t\notin S$. The exceptional points of $p_a$ are $\infty$ and possibly one
finite point, which would be a totally ramified fixed point, hence the critical point $a/2$ with $p_a(a/2)=a/2$; this
means $a(2-a)=0$, so it happens only for $a=2$, at $z=1$. If $t$ is not exceptional, its backward orbit is infinite
and avoids $S$, and as in Lemma~\ref{lem:orbit} it consists of zeros and poles of $\tilde c$, which is impossible. If
$a=2$ and $t=1$, then $p_2(z)-1=(z-1)^2$ and $(z-2)/z$ is a unit at $1$, so $\operatorname{ord}_1\tilde c=
2\operatorname{ord}_1\tilde c$, a contradiction. Hence $\tilde c=Cz^{\nu}(z-a)^{\nu'}$ with $C\ne0$. Since
$p_a(z)-a=z(z-a)$,
\[
Cz^{\nu}(z-a)^{\nu'}=\varepsilon C\,z^{-e}(z-a)^e\,p_a(z)^{\nu} z^{\nu'}(z-a)^{\nu'}.
\]
The roots of $p_a$ are not $0$ or $a$, because $p_a(0)=p_a(a)=a\ne0$. Comparing orders at a root of $p_a$ gives
$\nu=0$; at $a$ it gives $e=0$; at $0$ it gives $\nu'=0$; then $\varepsilon=1$.
\end{proof}

\begin{theorem}\label{thm:F2}
Let $a\ne0$ and $x_0$ be algebraic numbers such that $x_n\to\infty$. Then $K_a(x_0)$ is transcendental.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:orbcollapse}(3) no factor of $K_a(x_0)$ vanishes, and the product converges because $|1/x_m|$
decreases geometrically once $|x_n|>1/\rho_a$. The proof of Lemma~\ref{lem:Ftrans}, with $1-w$ replaced by $1-aw$,
$\sigma f=f\circ T_a$ (again $v(\sigma f)=2v(f)$, as $T_a(w)=w^2+O(w^3)$) and Lemma~\ref{lem:orbita} in place of
Lemma~\ref{lem:orbit}, shows that $F_a$ is transcendental over $\CC(w)$. Apply Becker's theorem
(Section~\ref{sec:values}) with $m=1$, $p=p_a$, $f_1=F_a$, $a_1=1-aw$, $b_1=0$. Here $d=2$ and the equation for $\rho$
is $\rho+|a|\rho+|a|\rho^2=1$, so $\rho=\rho_a$, and $F_a$ has algebraic coefficients and converges on
$U=\{|w|<\rho_a\}$ by Lemma~\ref{lem:orbcollapse}(2). Choose $N$ with $|x_N|>1/\rho_a$ and put $\alpha=1/x_N\in U_T\cap U$.
Then $T_a^k\alpha=1/x_{N+k}$ is never $1/a$, the only zero of $a_1$, by Lemma~\ref{lem:orbcollapse}(3). So
$F_a(1/x_N)$ is transcendental, and so is $K_a(x_0)=P_NF_a(1/x_N)$, since $P_N$ is a nonzero algebraic number.
\end{proof}

For $a=1$ this is Remark~\ref{rem:algebraic}.

\subsection{\texorpdfstring{The case $a=-1$: irrationality exponent $36/17$}{The case a = -1: irrationality exponent 36/17}}

From now on $a=-1$, $x_0\ge2$ is an integer, $x_{n+1}=x_n^2+x_n-1$, $K=K_{-1}(x_0)=\prod_{n\ge0}(1+1/x_n)$,
$F=F_{-1}$ and $T(w)=w^2/(1+w-w^2)$. For $x_0=2$ the orbit is $2,5,29,869,756029,\dots$ and
\[
K=\frac32\cdot\frac65\cdot\frac{30}{29}\cdot\frac{870}{869}\cdots=1.86421420342667515922\ldots
\]
By Lemma~\ref{lem:orbcollapse}, $P_n=M_n/x_{n-1}$ with $M_n=(x_0+1)\prod_{j\le n-2}(x_j+1)$ and
$x_j+1=(x_0+1)\prod_{i<j}x_i$. The numbers $x_j$ are pairwise coprime, and
\begin{equation}\label{eq:congm1}
x_n\equiv-1\pmod\ell\qquad\text{for every prime }\ell\mid(x_0+1)\,x_0x_1\cdots x_{n-1}.
\end{equation}
In particular $M_n$ is coprime to $x_{n-1}x_n$. Since $\rho_{-1}=\sqrt2-1$ and $x_1\ge5$, we have $K=P_nF(1/x_n)$ for
$n\ge1$, and $P_n/K=1+O(1/x_n)$. Put
\begin{gather*}
\varphi(y)=y^4+5y^3+8y^2+4y-1,\qquad\psi(y)=y^3+3y^2-3,\\
R(v)=\frac{v^4\varphi(1/v)}{(1+v)\,v^3\psi(1/v)}=\frac{1+5v+8v^2+4v^3-v^4}{(1+v)(1+3v-3v^3)}.
\end{gather*}

\begin{lemma}\label{lem:R44}
$R$ is the $[4/4]$ Pad\'e approximant of $F$, and $F(v)-R(v)=3v^9+O(v^{10})$. Moreover $\operatorname{Res}(\varphi,\psi)=-1$
and $\varphi(-1)=\psi(-1)=-1$.
\end{lemma}

\begin{proof}
Finite exact computations, in \texttt{orbit\_fillers.py} and \texttt{verify\_f1.py} (directory \texttt{anc/orbits/}).
The coefficients of $F$ up to
$w^{15}$ are those of $\prod_{m\le3}(1+T^m(w))$, namely $1,1,1,0,2,-2,5,-8,17,-32,\dots$, and
$F\cdot(1+v)(1+3v-3v^3)-(1+5v+8v^2+4v^3-v^4)=3v^9-4v^{10}+O(v^{11})$.
\end{proof}

\begin{theorem}\label{thm:F1}
Let $x_0\ge2$ be an integer, and for $n\ge1$ put $y=x_{n+1}$ and
\[
S_n=P_n\,\frac{\varphi(y)}{x_n^2\,\psi(y)}=\frac{M_n\,\varphi(y)}{x_{n-1}x_n^2\,\psi(y)}.
\]
Then $S_n=P_{n+1}R(1/x_{n+1})$, this fraction is in lowest terms, so $S_n$ has denominator
$q_n=x_{n-1}x_n^2\psi(x_{n+1})=x_n^{17/2}(1+O(x_n^{-1/2}))$, and
\[
K-S_n=3K\,x_n^{-18}\bigl(1+O(1/x_n)\bigr).
\]
Consequently $K$ is transcendental and $\mu(K)\ge36/17$; with Theorem~\ref{thm:F1upper} below, $\mu(K)=36/17$.
\end{theorem}

\begin{proof}
\emph{The identity.} $P_{n+1}=P_n(x_n+1)/x_n$ and $1+1/y=(y+1)/y=x_n(x_n+1)/y$, so
\[
\frac{P_{n+1}}{1+1/y}=P_n\,\frac{y}{x_n^2},
\]
the ``second collapse''. Since $1+5/y+\dots-1/y^4=\varphi(y)/y^4$ and $1+3/y-3/y^3=\psi(y)/y^3$, this gives
$P_{n+1}R(1/y)=S_n$.

\emph{Lowest terms.} Let $\ell$ be a prime dividing $x_{n-1}x_n$. Then $\ell\nmid M_n$, and $y\equiv-1\pmod\ell$ by
\eqref{eq:congm1}, so $\varphi(y)\equiv\varphi(-1)=-1$. Let $\ell$ be a prime dividing $\psi(y)$. Then $\ell\nmid\varphi(y)$,
because $\operatorname{Res}(\varphi,\psi)=-1$ is a $\ZZ[y]$-combination of $\varphi$ and $\psi$. If $\ell\mid M_n$, then
$\ell$ divides $x_0+1$ or some $x_j$ with $j\le n-3$, so $y\equiv-1$ and $\psi(y)\equiv-1\pmod\ell$, a contradiction.
The size of $q_n$ follows from $x_{n-1}=\sqrt{x_n+5/4}-\frac12$ and $y=x_n^2+x_n-1$.

\emph{Error.} By Lemma~\ref{lem:R44} and Lemma~\ref{lem:orbcollapse}(2), $F-R=v^9h(v)$ with $h$ holomorphic near $0$
and $h(0)=3$. So $K-S_n=P_{n+1}(F-R)(1/y)=3P_{n+1}y^{-9}(1+O(1/y))$, and $y^{-9}=x_n^{-18}(1+O(1/x_n))$.

\emph{Consequences.} The errors are positive for large $n$ and tend to $0$, and $K-S_n\ge c\,q_n^{-36/17}$ with
$c>0$. As in Corollary~\ref{cor:lower}, $K$ is irrational, $\mu(K)\ge36/17$, and by Roth's theorem $K$ is
transcendental.
\end{proof}

\begin{remark}[why $36/17$]\label{rem:3617}
A generic $[4/4]$ approximant $P_{n+1}\,(A/B)(1/x_{n+1})$ has denominator $x_n\,x_{n+1}^4\approx x_n^9$ and error
$\asymp x_{n+1}^{-9}\asymp x_n^{-18}$, so exponent $2$. The denominator of $R$ contains the factor $1-av=1+v$ of the
functional equation, and $P_{n+1}/(1+1/x_{n+1})=P_nx_{n+1}/x_n^2$ has denominator $x_{n-1}x_n^2\approx x_n^{5/2}$
instead of $x_nx_{n+1}\approx x_n^3$. This saves half a power: $D=\frac52+6=\frac{17}2$ and $18/D=36/17$. In terms of
$w=1/x_n$, $S_n=P_n\cdot[8/6](w)$ with $[8/6](w)=(1+w)R(T(w))$, an entry of contact order $18$.

The exponent $12/5$ of Theorem~A is the case $a=1$ of the same mechanism. There $p_n/q_n=P_{n+1}R_1(1/x_{n+1})$ with
$R_1(v)=(1-2v)/(1-v)$, the normal $[1/1]$ Pad\'e approximant of $F_1=F$ ($F-R_1=v^3+O(v^4)$). Its denominator is
$1-av=1-v$, so $D=\frac12+2=\frac52$, $E=6$ and $E/D=12/5$; in terms of $w$, $(1-w)R_1(T(w))$ is the $[2/0]$ entry
$1-w-w^2$ of Remark~\ref{rem:pade}.

The $[7/7]$ Pad\'e approximant of $F$ also has the factor $1+v$ in its denominator, with contact order $15$; it gives
approximants with denominators $\asymp x_n^{29/2}$ and errors $\asymp x_n^{-30}$, i.e.\ exponent $60/29<36/17$. They are
$P_n\cdot[14/12](1/x_n)$, the eighth filler below.
[Numerical] In the exact continued fraction of $K$ for $x_0=2,3,7$, up to $q\approx2^{2497},2^{1799},2^{1481}$, every
$S_n$ is a convergent, followed by a partial quotient $b$ with $\log b/\log q$ close to $2/17=0.1176$ (it is $0.1158$
at $x_0=2$, $n=7$). A second family, with $\log b/\log q$ tending to about $0.07$, matches $2/29=0.069$ from the $[7/7]$ entry. All
other partial quotients are below $2^{13}$ (\texttt{anc/orbits/cf.py}).
\end{remark}

\subsubsection*{The upper bound}
Table~\ref{tab:chain} lists ten Pad\'e approximants $A/B$ of $F$ in the variable $w$. Each pair $A,B\in\ZZ[w]$ is
coprime and primitive, $B(-1)\ne0$, and $FB-A=\kappa B(0)\,w^E+O(w^{E+1})$ with $\kappa\ne0$. Moreover $B(0)\ne0$:
the values of $B(0)$ in the order of the table are $1,3,3,9,1,8,4,2,1,1$. Hence $A(0)=F(0)B(0)=B(0)\ne0$, $A/B$ is
holomorphic near $0$, and the polynomials $\tilde A$, $\tilde A_1$, $\tilde B$ defined next have degrees exactly
$d_A$, $d_A-i$, $d_B$, with constant terms $\operatorname{lc}A$, $\operatorname{lc}A$, $\operatorname{lc}B$. Write
$A=(1+w)^iA_1$ with $A_1(-1)\ne0$, $d_A=\deg A$, $d_B=\deg B$, $\tilde A(x)=x^{d_A}A(1/x)$,
$\tilde A_1(x)=x^{d_A-i}A_1(1/x)$, $\tilde B(x)=x^{d_B}B(1/x)$, and $\delta=1$ if $i=0$, $\delta=0$ if $i\ge1$. The
polynomials themselves are in \texttt{anc/orbits/orbit\_fillers.json} and \texttt{.log}.

\begin{table}[ht]
\small
\setlength{\arraycolsep}{4pt}
\[
\begin{array}{lrrrrrrrrrrrr}
\text{entry} & d_A & d_B & i & E & \kappa & \tilde A(-1) & \tilde B(-1) & \operatorname{lc}A & \operatorname{lc}B
 & |\mathcal R| & D & s\\\hline
{}[8/6]  & 8 & 6 & 0 & 18 & 3 & -1 & -1 & -1 & -1 & 1 & 17/2 & 19/2\\
{}[10/10] & 10 & 10 & 0 & 21 & 2 & 2 & 11 & -1 & 9 & 3^{22} & 21/2 & 21/2\\
{}[11/10] & 11 & 10 & 1 & 22 & -4/3 & 0 & 9 & 2 & 9 & 3^{22} & 11 & 11\\
{}[11/11] & 11 & 11 & 0 & 23 & -8/9 & 4 & -5 & 4 & 18 & 2\cdot3^{46} & 23/2 & 23/2\\
{}[11/12] & 11 & 12 & 3 & 24 & -1 & 0 & 2 & -1 & 2 & 1 & 12 & 12\\
{}[12/12] & 12 & 12 & 0 & 25 & 1/8 & -4 & 21 & -4 & -2 & 2^{76} & 25/2 & 25/2\\
{}[13/12] & 13 & 12 & 1 & 26 & -1/4 & 0 & -1 & -2 & -1 & 2^{52} & 13 & 13\\
{}[13/13] & 13 & 13 & 0 & 27 & -1/2 & -2 & 11 & -3 & -1 & 2^{27} & 27/2 & 27/2\\
{}[14/12] & 14 & 12 & 0 & 30 & 1 & 1 & -6 & 1 & -6 & 1 & 29/2 & 31/2\\
{}[17/16] & 17 & 16 & 1 & 36 & 3 & 0 & -1 & -1 & -1 & 1 & 17 & 19
\end{array}
\]
\caption{The covering chain for $a=-1$. Here $\mathcal R=\operatorname{Res}(\tilde A_1,\tilde B)$,
$D=\max(d_A,d_B)+\delta/2$ and $s=E-D$. The first and last rows are $S_n=P_n[8/6](1/x_n)$ and
$S_{n+1}=P_n[17/16](1/x_n)$; the other eight are the fillers. Computed in \texttt{orbit\_fillers.py}.}
\label{tab:chain}
\end{table}

For a row of the table put $\gamma_n=P_nA(1/x_n)/B(1/x_n)$ and, with $x=x_n$,
\begin{gather*}
Q_n=x_{n-1}^{\delta}\,x^{(d_A-d_B)^+}\,|\tilde B(x)|,\\
N_n=\pm M_n\,x_{n-1}^{\,i-1+\delta}(x_{n-1}+1)^i\,x^{(d_B-d_A)^+}\tilde A_1(x).
\end{gather*}

\begin{lemma}[filler denominators]\label{lem:fillerden}
For every row of Table~\ref{tab:chain}, as $n\to\infty$:
\begin{enumerate}
\item $\gamma_n=N_n/Q_n$ with $N_n,Q_n\in\ZZ$, and $Q_n=x_n^{D}(c+o(1))$ for some $c>0$;
\item $K-\gamma_n=\kappa K\,x_n^{-E}(1+O(1/x_n))$;
\item $g_n=\gcd(N_n,Q_n)$ divides
\begin{gather*}
|\tilde A(-1)|^{\delta}\,|\operatorname{lc}A|^{(d_A-d_B)^+}\,|\operatorname{lc}B|^{(d_B-d_A)^+}\,
|\operatorname{Res}(\tilde A_1,\tilde B)|\cdot G_n,\quad\text{where}\\
G_n=\gcd\bigl(M_nx_{n-1}^{\,i-1+\delta}(x_{n-1}+1)^i,\,\tilde B(x_n)\bigr);
\end{gather*}
every prime factor of $G_n$ divides $\tilde B(-1)$, and $G_n\le C_1e^{C_2n}$. Hence the reduced denominator of
$\gamma_n$ is at least $Q_n\,x_n^{-o(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $A(1/x)/B(1/x)=x^{d_B-d_A}\tilde A(x)/\tilde B(x)$ and $\tilde A(x)=(x+1)^i\tilde A_1(x)$. Since
$x_n+1=x_{n-1}(x_{n-1}+1)$, the factor $(x_n+1)^i$ cancels $x_{n-1}$ from $P_n=M_n/x_{n-1}$ when $i\ge1$. The size of
$Q_n$ follows from $x_{n-1}=x_n^{1/2}(1+O(x_n^{-1/2}))$ and $\deg\tilde B=d_B$, which holds because $B(0)\ne0$.
(2) As in Lemma~\ref{lem:filler}: $K-\gamma_n=P_n(F-A/B)(1/x_n)$; since $B(0)\ne0$, $A/B$ is holomorphic near $0$ and
$F-A/B=\kappa w^E(1+O(w))$ there; and
$P_n/K=1+O(1/x_n)$.

(3) For integers, $\gcd(N,abc)$ divides $\gcd(N,a)\gcd(N,b)\gcd(N,c)$, and $\gcd(N_1N_2,b)$ divides
$\gcd(N_1,b)\gcd(N_2,b)$. We use three facts. (i) For $f\in\ZZ[x]$ and $k\ge1$, $\gcd(f(x),x^k)$ divides $f(0)^k$,
because $x^k$ divides $(f(x)-f(0))^k\equiv(-f(0))^k\pmod{f(x)}$. (ii) $\gcd(\tilde A_1(x),\tilde B(x))$ divides
$\operatorname{Res}(\tilde A_1,\tilde B)$, which is a $\ZZ[x]$-combination of $\tilde A_1$ and $\tilde B$; it is nonzero
because $\tilde A_1(0)=\operatorname{lc}A$ and $\tilde B(0)=\operatorname{lc}B$ are nonzero and a common root $z\ne0$
would give a common root $1/z$ of $A$ and $B$. (iii) By \eqref{eq:congm1}, $M_n$, $x_{n-1}$ and $x_{n-1}+1$ are coprime
to $x_n$ (note $x_{n-1}(x_{n-1}+1)=x_n+1$), and $M_n$ and $x_n$ are coprime to $x_{n-1}$.

\emph{The factor $x_{n-1}^\delta$} ($i=0$): modulo $x_{n-1}$, $N_n\equiv\pm M_n x_n^{(d_B-d_A)^+}\tilde A(-1)$ with the
first two factors invertible, so the gcd divides $\tilde A(-1)\ne0$.
\emph{The factor $x^{(d_A-d_B)^+}$} (then $(d_B-d_A)^+=0$): the other factors of $N_n$ are coprime to $x$, so by (i)
the gcd divides $\tilde A_1(0)^{d_A-d_B}=(\operatorname{lc}A)^{d_A-d_B}$.
\emph{The factor $\tilde B(x)$}: the gcd divides $G_n\cdot\gcd(x^{(d_B-d_A)^+},\tilde B(x))\cdot\gcd(\tilde A_1(x),\tilde B(x))$,
which divides $G_n\,(\operatorname{lc}B)^{(d_B-d_A)^+}\operatorname{Res}(\tilde A_1,\tilde B)$ by (i) and (ii).

\emph{The bound for $G_n$.} Every prime $\ell$ dividing $M_nx_{n-1}(x_{n-1}+1)$ divides $x_0+1$ or some $x_j$ with
$j\le n-1$, so $x_n\equiv-1\pmod\ell$ by \eqref{eq:congm1}; if $\ell\mid G_n$ then $\ell\mid\tilde B(-1)$, which is
nonzero since $B(-1)\ne0$. For such $\ell$, put $c_\ell=v_\ell(x_0+1)+\max_jv_\ell(x_j)$, which is finite because $\ell$
divides at most one $x_j$ (and none if $\ell\mid x_0+1$). Then $v_\ell(x_j+1)\le c_\ell$ for all $j$, so
$v_\ell(M_n)\le nc_\ell$ and $v_\ell(G_n)\le(n+2i)c_\ell$. This gives $G_n\le C_1e^{C_2n}$, and $e^{C_2n}=x_n^{o(1)}$
because $x_n\ge2^{2^n}$.
\end{proof}

\begin{remark}[the self-case of $\lbrack14/12\rbrack$]\label{rem:selfcase}
In the proof of Theorem~\ref{thm:upper}, the case $p/q=\alpha_n$ was handled by comparing $\alpha_n$ with a
neighbouring approximant. Here that comparison is not enough for the row $[14/12]$: we need its reduced denominator to be
at least $x_n^{(17/36)\cdot30-o(1)}=x_n^{85/6-o(1)}$, while comparison with $[13/13]$ gives only $q\gg x_n^{27/2}$ and
comparison with $S_{n+1}$ only $q\gg x_n^{30-17}=x_n^{13}$. Lemma~\ref{lem:fillerden} settles it: for $[14/12]$ we have
$i=0$, $\tilde A(-1)=1$, $\operatorname{lc}A=1$ and $\operatorname{Res}(\tilde A,\tilde B)=\pm1$, so
$g_n\mid G_n=\gcd(M_n,\tilde B(x_n))$, a number composed of the primes $2,3$ of $\tilde B(-1)=-6$ with exponents $O(n)$.
So the reduced denominator is $x_n^{29/2-o(1)}$, and $29/2>85/6$. [Numerical] For $x_0=2,3$ and $3\le n\le7$, the
exact gcd of every filler equals $G_n$ and divides the bound of Lemma~\ref{lem:fillerden}(3); the largest loss is
$x_n^{0.59}$, for $[14/12]$ at $x_0=2$, $n=3$ (\texttt{orbit\_fillers.log}, \texttt{gate\_ref/gate\_check.log}).
\end{remark}

\begin{theorem}\label{thm:F1upper}
There are $c>0$ and $q_0$ such that $|K-p/q|\ge c\,q^{-36/17}$ for every rational $p/q$ with $q\ge q_0$. Hence
$\mu(K)\le36/17$.
\end{theorem}

\begin{proof}
Fix a large $n$ and let $\vartheta_0,\dots,\vartheta_9$ be the approximants of the rows of Table~\ref{tab:chain} in order, so
$\vartheta_0=S_n$, $\vartheta_9=S_{n+1}$ and $\vartheta_1,\dots,\vartheta_8$ are the fillers $\gamma_n$. Let $Q_j$ be their denominators
from Lemma~\ref{lem:fillerden}(1) (with $Q_0=q_n$, $Q_9=q_{n+1}$), $e_j=|K-\vartheta_j|$, and $t_j=1/(2Q_je_j)$. By
Theorem~\ref{thm:F1} and Lemma~\ref{lem:fillerden}, $Q_j\asymp x_n^{D_j}$ and $e_j\asymp x_n^{-E_j}$, so
$t_j\asymp x_n^{s_j}$, where
\[
(s_0,\dots,s_9)=\bigl(\tfrac{19}2,\tfrac{21}2,11,\tfrac{23}2,12,\tfrac{25}2,13,\tfrac{27}2,\tfrac{31}2,19\bigr)
\]
is strictly increasing. Hence $t_0<t_1<\dots<t_9$ for large $n$, and $t_9$ at level $n$ is $t_0$ at level $n+1$ (both
come from $S_{n+1}$). So the intervals $(t_{j-1},t_j]$, $1\le j\le9$, over all $n\ge n_0$, partition $(t_0(n_0),\infty)$.
In particular the $\vartheta_j$ are pairwise distinct for large $n$, since their errors have distinct orders. Let $p/q$ be
in lowest terms with $q\in(t_{j-1},t_j]$.

\emph{Case $p/q\ne\vartheta_j$.} Lemma~\ref{lem:cover} gives $|K-p/q|\ge1/(2qQ_j)$. Since $q>t_{j-1}\gg x_n^{s_{j-1}}$, we
get $Q_j\ll x_n^{D_j}\ll q^{D_j/s_{j-1}}$ and $|K-p/q|\gg q^{-1-D_j/s_{j-1}}$. The exponents are
\[
\tfrac{40}{19},\ \tfrac{43}{21},\ \tfrac{45}{22},\ \tfrac{47}{23},\ \tfrac{49}{24},\ \tfrac{51}{25},\ \tfrac{53}{26},\
\tfrac{56}{27},\ \tfrac{65}{31}\qquad(j=1,\dots,9),
\]
all at most $40/19=2.105\ldots<36/17=2.117\ldots$.

\emph{Case $p/q=\vartheta_9=S_{n+1}$.} Then $q=q_{n+1}$ and $|K-p/q|\gg q^{-36/17}$ by Theorem~\ref{thm:F1}.

\emph{Case $p/q=\vartheta_j$, $1\le j\le8$.} By Lemma~\ref{lem:fillerden}(3), $q\ge Q_jx_n^{-o(1)}\ge x_n^{D_j-o(1)}$, so
$|K-p/q|=e_j\gg x_n^{-E_j}\ge q^{-E_j/D_j-o(1)}$. Here $E_j/D_j=2$ for $j\le7$ and $E_8/D_8=60/29=2.068\ldots$, both
less than $36/17$; so $|K-p/q|\ge q^{-36/17}$ for large $q$.

All constants depend only on $x_0$, which proves the theorem.
\end{proof}

Theorems~\ref{thm:F1} and~\ref{thm:F1upper} give: \emph{for every integer $x_0\ge2$, $K_{-1}(x_0)$ is transcendental
and $\mu(K_{-1}(x_0))=36/17$.} The margin is small: the worst covering step has exponent $40/19$, which falls short of
$36/17$ by $0.012$.

\begin{remark}[relation to generalized Hone series]\label{rem:hone}
Since $P_{n+1}-P_n=P_n/x_n$, we have $K=1+1/x_0+\sum_{n\ge1}M_n/(x_{n-1}x_n)$, a fast converging series of rationals in
lowest terms. Duverney, Kurosawa and Shiokawa \cite{DKS20} compute the exact irrationality exponents of series
$\sum Y_n/X_n$ ($X_n,Y_n$ integers) that generalise those of Hone \cite{Hon15}. Their hypotheses include
(i) $\log|Y_{n+2}|=o(\log X_n)$ and (ii) $\liminf\log X_{n+1}/\log X_n>2$. For the natural representation
$X_n=x_{n-1}x_n$, $Y_n=M_n$ both fail: $\log M_{n+2}\asymp\log(x_{n-1}x_n)$, and $\log X_{n+1}/\log X_n\to2$. In any
case their formula $\mu=\max\bigl(\limsup\frac{\log X_{n+1}}{\log X_n},\,2+(\liminf\frac{\log X_{n+1}}{\log X_n}-1)^{-1}\bigr)$
always gives $\mu\ge(3+\sqrt5)/2>36/17$, so no representation of $K$ satisfies their hypotheses.
\end{remark}

\begin{remark}[degree $d\ge3$]\label{rem:F8}
Let $d\ge3$, $p(x)=x^d-x^{d-1}+1$, $x_0\ge2$ an integer, $x_{n+1}=p(x_n)$ and $K=\prod_{n\ge0}(1-1/x_n)$. Then
$\mu(K)=d$. Indeed $x_{m+1}-1=x_m^{d-1}(x_m-1)$, so $P_n=\prod_{m<n}(1-1/x_m)=M_n/x_{n-1}$ with $M_1=x_0-1$,
$M_{n+1}=M_nx_{n-1}^{d-2}(x_{n-1}-1)$, and the fraction is in lowest terms because $x_m\equiv1$ modulo $x_0-1$ and modulo
every $x_j$, $j<m$. The error $P_n-K=P_n\bigl(1-\prod_{m\ge n}(1-1/x_m)\bigr)$ lies between $K/x_n$ and $2/x_n$, and
$x_n\asymp x_{n-1}^d$; so $\mu(K)\ge d$. Conversely, for $q$ between $t_n=1/(2x_{n-1}(P_n-K))\asymp x_{n-1}^{d-1}$ and
$t_{n+1}$, Lemma~\ref{lem:cover} with $P_{n+1}$ gives $|K-p/q|\gg q^{-1}x_n^{-1}\gg q^{-1-d/(d-1)}$ unless
$p/q=P_{n+1}$, where the error is $\asymp q^{-d}$; and $1+d/(d-1)\le d$ for $d\ge3$. Transcendence of $K$ is due to McLaughlin \cite{McL07}, since
$1/K=\prod(1+1/z_n)$ with $z_n=x_n-1$ and $z_{n+1}=z_n(z_n+1)^{d-1}$ of degree $d\ge3$; here it also follows from Roth's
theorem. For $d=2$ this is Sylvester's sequence, where $1+d/(d-1)=3$ and the extra approximants of Theorem~A are
needed. The series analogue $\sum_m\sum_{j=1}^{d-1}x_m^{-j}=1/(x_0-1)$ telescopes and is rational
(\texttt{anc/orbits/f8.py}).
\end{remark}

\subsection{Controls}\label{sec:orbcontrols}
\begin{itemize}
\item $a=0$: here $K_0=F_0=1$. Lemma~\ref{lem:orbita} fails, as it must: the factor $1-0\cdot w$ is $1$, so
$c=1$ solves $c=(1-0\cdot w)^ec(Tw)$ for every $e$, and $0$ is a finite exceptional point of $z\mapsto z^2$.
\item $a=2,4,-2$: these are the $a$ for which $p_a$ is conjugate to $z^2$ or to $z^2-2$. The products are classical
Mahler-type numbers, and they are transcendental, in accordance with Theorem~\ref{thm:F2}, not counterexamples to it.
With $\Pi(t)=\prod_{n\ge0}(1-t^{2^n})$: for $a=2$, $K_2=(1-t)\Pi(t)$ with $t=1/(x_0-1)$; for $a=4$,
$K_4=\bigl((1-t)\Pi(t)\bigr)^2$ with $t+1/t=x_0-2$; for $a=-2$, $K_{-2}=(1-t^3)\Pi(t^3)/\bigl((1-t)\Pi(t)\bigr)$ with
$t+1/t=x_0+1$ (checked to $1000$ digits, \texttt{anc/orbits/f2\_controls.py}). For $a=2$ the proof of
Lemma~\ref{lem:orbita} passes through its exceptional point $z=1$.
\item The algebraic control is outside the family: $x_{n+1}=x_n^2-2$ with the factor $1-1/x$
(Section~\ref{sec:controls}). There the analogue of Lemma~\ref{lem:orbita} fails at its first step: the point $z=1$, a
zero of $1-1/z$, has $p(1)=-1$, so preimages of points outside $\{0,1,\infty\}$ can land on it.
\item $a=3$ has the same conjugacy class as $a=-1$ ($p_a$ is conjugate to $t^2+a/2-a^2/4$, and $a/2-a^2/4=-3/4$ for
both), and the collapse holds, but the factor $1-3/x$ sits differently. [Numerical] The continued fraction of $K_3(4)$
up to $q\approx2^{1245}$ has no partial quotient above $2^{11}$ (\texttt{anc/orbits/cf.py}; the Pad\'e table of $F_3$ is
in \texttt{table\_a3.json}), so there is no numerical sign of the mechanism of Remark~\ref{rem:3617} here. We make no claim about $\mu(K_3)$; Theorem~\ref{thm:F2} still gives transcendence.
\end{itemize}

\section{Computations}\label{sec:anc}

The directory \texttt{anc/} contains Python scripts (python-flint, sympy, mpmath), to be run from inside
\texttt{anc/}, and their outputs as \texttt{.log} files: \texttt{verify.py} (Theorem~\ref{thm:S}); \texttt{cf.py},
\texttt{fac.py}, \texttt{levels.py}, \texttt{fold.py} (Remark~\ref{rem:cf}); \texttt{ser.py}, \texttt{pade44.py}
(Section~\ref{sec:upper}); \texttt{task3\_check.py} (Sections~\ref{sec:function}--\ref{sec:values});
\texttt{controls.py}, \texttt{cheb\_control.py} (Section~\ref{sec:controls}, digits of $K$, $C$, $h_\infty$).

The subdirectory \texttt{anc/orbits/} belongs to Section~\ref{sec:orbits}; its scripts are run from inside
\texttt{anc/orbits/} (those in \texttt{gate\_ref/} from inside that folder). \texttt{orbit\_fillers.py} checks
Lemma~\ref{lem:R44}, the $[7/7]$ entry, all rows of Table~\ref{tab:chain} (numerators, denominators, contact orders,
leading coefficients, resultants, written to \texttt{orbit\_fillers.json}), the covering exponents, and
Lemma~\ref{lem:fillerden}(3) on exact reduced denominators. The other files are the exploratory scripts (common code
\texttt{fa.py}): \texttt{verify\_f1.py}, \texttt{pade86.py}, \texttt{chain.py}, \texttt{blocks.py}
(Theorem~\ref{thm:F1}); \texttt{table.py} with \texttt{table\_*.json} (Pad\'e tables for $a=-1,1,3$); \texttt{cf.py}
(Remark~\ref{rem:3617}); \texttt{orbit\_lemma\_check.py} (Lemma~\ref{lem:orbita}); \texttt{f2\_controls.py},
\texttt{f8.py} (Section~\ref{sec:orbcontrols}, Remark~\ref{rem:F8}). The scripts in \texttt{anc/orbits/gate\_ref/}
recheck Theorem~\ref{thm:F1}, the chain, the reduced denominators, Remark~\ref{rem:F8} and the controls independently
of \texttt{fa.py}.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}